\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={All equality cases of the Alexandrov\textendash Fenchel inequality for arbitrary compact convex bodies},pdfauthor={Julius Chandler}}
\newcommand{\leanrepo}{\url{https://github.com/xttglobal/alexandrov-fenchel-equality}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem*{corollary*}{Corollary}

\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spn}{span}
\newcommand{\Cc}{\mathbf{C}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\lean}[1]{\nolinkurl{#1}}

\makeatletter
\newcommand{\citen}[1]{\begingroup\def\@cite##1##2{##1}\cite{#1}\endgroup}
\makeatother

\begin{document}

\title[Equality cases of the Alexandrov--Fenchel inequality]{All equality cases of the Alexandrov--Fenchel inequality for arbitrary compact convex bodies}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{28 November 2026}

\begin{abstract}
We extend Shenfeld and van Handel's Alexandrov--Fenchel equality criterion from polytopal to arbitrary compact convex references in every dimension $n\geq 2$, including references with empty interior. Zero mixed pairing gives equality. At positive pairing, equality holds precisely when the support functions agree, after a positive dilation, translation and finitely many degenerate-pair corrections, on the support of mixed area with the unit ball and the references. We prove Schneider's support conjecture for arbitrary triples in dimension four and, by projection, for a ball and three bodies in dimension five. Extreme normals therefore suffice for the positive-pairing test in dimensions three through five.
\end{abstract}

\maketitle

\section{The equality and support theorems}\label{sec:theorems}

Fix $n-2$ reference bodies $\Cc=(C_1,\dots,C_{n-2})$ in $\mathbb{R}^n$, $n\geq 2$. All bodies are nonempty, compact and convex. Mixed volume $V$ is the symmetric multilinear polarization of volume under Minkowski addition. Write $V_{\Cc}(K,L)=V(K,L,C_1,\dots,C_{n-2})$.

The support function $h_{T}(u)=\max_{x\in T}\langle u,x\rangle$ gives the signed offset of the supporting plane with unit normal $u$. The mixed area measure on the unit sphere satisfies $\int h_T\,\dif S_{K,\Cc}=nV_{\Cc}(T,K)$ for every $T$. Taking $K$ to be the unit ball $B$ gives the test directions $F_{\Cc}=\supp S_{B,\Cc}$, fixed by the references alone.

A \textbf{degenerate pair} $(M,N)$ for $\Cc$ consists of bodies in distinct translation classes with $V_{\Cc}(M,N)=0$ and $V_{\Cc}(M,B)=V_{\Cc}(N,B)$ \cite[Definition 2.10]{ref1}.

\begin{theorem}\label{thm:equality}
If $V_{\Cc}(K,L)>0$, equality in the Alexandrov--Fenchel inequality
\[
V_{\Cc}(K,L)^2\geq V_{\Cc}(K,K)V_{\Cc}(L,L)
\]
holds if and only if there exist $a>0$, $v\in\mathbb{R}^n$ and finitely many degenerate pairs $(M_j,N_j)$ for $\Cc$ such that
\[
h_{K+\sum_jN_j}(u)=h_{aL+v+\sum_jM_j}(u)\quad(u\in F_{\Cc}).
\]
\end{theorem}
The sum may be empty, in which case $K$ and $aL+v$ have the same supporting planes in the test directions. At zero pairing, the inequality and nonnegativity force equality \cite[Remark 2.6]{ref1}. The pairing vanishes precisely when some nonempty subfamily of the full indexed tuple $(K,L,C_1,\dots,C_{n-2})$ has Minkowski sum of affine dimension below its cardinality \cite[Lemma 2.2]{ref1}.

For example, take a unit coordinate cube $C_1$ in $\mathbb{R}^4$, a square face $C_2$ parallel to the first two axes, and unit segments $M,N$ along those axes \cite[Example 2.12]{ref1}. The square and segments have planar sum, so $V_{\Cc}(M,N)=0$. Exchanging the axes preserves the references up to translation and fixes $B$, giving the balance condition $V_{\Cc}(M,B)=V_{\Cc}(N,B)$. The boxes $K=C_1+M$ and $L=C_1+N$ have positive pairing by the dimension test. They are elongated along different axes, yet $K+N=L+M$ gives equality.

Schneider conjectured that extreme normals determine mixed-area support [\citen{ref6}, Conjecture 3.5; \citen{ref2}, Conjecture 1.6]. The \textbf{touching cone} $T(K,u)$ is the least face containing $u$ of the normal cone at the face exposed by $u$. For an $(m-1)$-tuple $D$ in $\mathbb{R}^m$, let $\Ext(D)$ consist of the unit normals $u$ with $\dim\bigl(\bigl(\spn T\bigl(\sum_{i\in I}D_i,u\bigr)\bigr)^\perp\bigr)\geq|I|$ for every nonempty index set $I$.

\begin{theorem}\label{thm:support}
For any triple $D$ of bodies in $\mathbb{R}^4$, $\supp S_D=\overline{\Ext(D)}$. For any triple $C$ of bodies in $\mathbb{R}^5$, $\supp S_{B,C}=\overline{\Ext(B,C)}$.
\end{theorem}

\begin{corollary*}
For positive mixed pairing in dimensions three, four and five, the support functions in Theorem~\ref{thm:equality} may be compared on $\Ext(B,\Cc)$.
\end{corollary*}

Shenfeld and van Handel treated arbitrary comparison bodies with polytopal references and proposed the general extension \cite[Theorems 2.13 and 13.1, \S16.1]{ref1}. They also treated $m$ copies of a body $M$ of dimension at least $m+2$ with smooth remaining references \cite[Theorem 14.6]{ref1}, and settled the repeated-reference case \cite[Theorems 2.2--2.4]{ref7}. For supercritical tuples, Hug and Reichert proved the supported criterion for macroids or smooth bodies \cite[Theorem 3.9(b) of the arXiv version]{ref3} and the extreme-normal criterion for polyoids or smooth bodies \cite[Theorem 1.2]{ref8}.

Van Handel and Wang proved $\supp S_D\subseteq\overline{\Ext(D)}$ in all dimensions and equality for $S_{K,\dots,K,L}$, including all pairs in dimension three \cite[Corollary 1.9 and Theorem 1.10]{ref2}. Sections~\ref{sec:local}--\ref{sec:ruled} prove the reverse inclusion in dimension four. For $u\in\Ext(B,C)$ in dimension five, choose a hyperplane through $u$ where the projected triple is extreme at $u$ \cite[Lemmas 1.20 and 2.6]{ref2}. The four-dimensional identity puts $u$ in its mixed-area support. The segment projection formula identifies the projected measure, up to a positive factor, with ambient mixed area having a segment normal to the hyperplane in the ball slot. Its support lies in $\supp S_{B,C}$ \cite[(2.3) and Lemma 2.8]{ref2}. Taking closures proves the identity. In dimensions three and four the same ball-slot argument uses the planar and three-dimensional identities. Continuity gives the corollary.

The main results of this paper are formally verified in Lean~4 with Mathlib. The Lean project, with build instructions and a table matching each result to its Lean declaration, is at \leanrepo.

\section{The kernel and the approximation of free entries}\label{sec:kernel}

Extend $V_{\Cc}$ bilinearly to support differences $f=h_K-h_L$, with $S_{f,\Cc}=S_{K,\Cc}-S_{L,\Cc}$. The integral formula of \S\ref{sec:theorems} becomes $\int g\,\dif S_{f,\Cc}=nV_{\Cc}(g,f)$ for all support differences $g$. Fix a body $H$ with $V_{\Cc}(H,H)>0$, and call $f$ \textbf{primitive} for $H$ if $V_{\Cc}(f,H)=0$. Alexandrov--Fenchel makes $V_{\Cc}(f,f)\leq 0$ for every primitive $f$. If moreover $V_{\Cc}(f,f)=0$, testing $f+tg$ for both signs of $t$ gives $V_{\Cc}(f,g)=0$ for every primitive $g$. Subtracting a multiple of $h_H$ makes any test primitive, so $V_{\Cc}(f,g)=0$ for every support difference $g$. Since support differences are dense in the continuous functions on the sphere, the integral formula then gives $S_{f,\Cc}=0$. In an equality case with $V_{\Cc}(K,L)>0$ both diagonals $V_{\Cc}(K,K)$ and $V_{\Cc}(L,L)$ are positive, and $h_K-ah_L$ with $a=\frac{V_{\Cc}(K,L)}{V_{\Cc}(L,L)}$ is primitive for $H=L$ with $V_{\Cc}(h_K-ah_L,h_K-ah_L)=0$. Conversely, if $S_{K,\Cc}=aS_{L,\Cc}$ with $a>0$, testing with $h_K$ and $h_L$ gives equality. This proportionality criterion is due to Aleksandrov and, independently, Fenchel and Jessen \cite[Lemma 2.1]{ref9}.

For $I\subseteq\{1,\dots,n-2\}$ let $E_I$ be the linear space parallel to the affine hull of $\sum_{i\in I}C_i$. Positive pairing implies $\dim E_I\geq|I|$ for every reference subfamily $I$. By the dimension test of \S\ref{sec:theorems}, applied to the full tuple $(B,B,C_1,\dots,C_{n-2})$, these bounds are equivalent to $V_{\Cc}(B,B)>0$. If $\dim E_I=|I|=r>0$, translate these entries into $E_I$. Projecting the remaining slots to $E_I^\perp$ removes the same positive factor $\frac{V_{E_I}((C_i)_{i\in I})}{\binom{n}{r}}$ from the three mixed volumes $V_{\Cc}(K,L)$, $V_{\Cc}(K,K)$ and $V_{\Cc}(L,L)$ \cite[Lemma 3.8 and \S12]{ref1}. Iterating this reduction leaves either a planar problem or a \textbf{critical} tuple, one with $\dim E_I\geq|I|+1$ for all nonempty $I$. In a critical tuple, the maximal nonempty index sets $I$ with $\dim E_I=|I|+1$ are called \textbf{blocks}; distinct blocks are disjoint. Entries that lie in no block are \textbf{free}. A critical tuple is \textbf{supercritical} if $\dim E_I\geq|I|+2$ for all nonempty $I$; it has no blocks. A block $I$ with $\dim E_I=d$ has $d-1$ entries. Write $\kappa_I$ for their mixed area measure computed in $E_I$, a measure on the unit sphere of $E_I$. An intrinsic support difference $p$, that is, a difference of support functions of bodies in $E_I$, lifts to $\mathbb{R}^n$ by homogeneous extension and orthogonal projection as $J_Ip=p\circ P_{E_I}$.

For a critical tuple we claim that a support difference $f$ is \textbf{null}, meaning $S_{f,\Cc}=0$, precisely when some vector $v$ and intrinsic support differences $p_I$, one for each block $I$, satisfy
\[
f(u)=\langle v,u\rangle+\sum_IJ_Ip_I(u)\quad(u\in F_{\Cc}),\quad\int p_I\,\dif\kappa_I=0.
\]
An intrinsic support difference $p$ with $\int p\,\dif\kappa_I=0$ is \textbf{balanced}, and $J_Ip$ is then a \textbf{balanced lift}. Writing $p=h_P-h_Q$ with bodies $P,Q$ in $E_I$, balance says that $P$ and $Q$ have the same mixed volume in $E_I$ with the block entries.

For a body $T$, call the mixed area measure $S_{T,\Cc}$, with $T$ in the free slot, an \textbf{exterior measure}. By symmetry of mixed volume and density of support differences, $f$ is null precisely when $\int f\,\dif S_{T,\Cc}=0$ for every body $T$. Every exterior measure is supported on $F_{\Cc}$ \cite[Lemma 2.4]{ref1}. Hence the displayed form implies nullity: the integral vanishes on the linear term because mixed area measures are centered, and on balanced lifts by the subspace product formula. For Theorem~\ref{thm:equality}, write a balanced lift as $J_I(h_P-h_Q)$. The bodies $P$ and $Q$ have equal ball pairing by the product formula. They have zero joint pairing, because together with the $d-1$ block entries they are $d+1$ bodies in the $d$-dimensional space $E_I$. So $(P,Q)$ is a degenerate pair unless $P$ and $Q$ are translates, and translations are absorbed into $v$. Conversely, a degenerate pair gives $p=h_M-h_N$ primitive for $B$ with $V_{\Cc}(p,p)=V_{\Cc}(M,M)+V_{\Cc}(N,N)\geq 0$. Hence $V_{\Cc}(p,p)=0$, and $p$ is null by the first paragraph. The product formula transfers the test set and the witnesses through each subfamily split off in the reduction above. In the plane, positive-pairing equality means $K=aL+v$ with $a>0$. This proves Theorem~\ref{thm:equality} given the kernel claim.

Along polytopal approximations, strictly positive deficits $V_{\Cc}(K,L)^2-V_{\Cc}(K,K)V_{\Cc}(L,L)$ can tend to zero. Passing the \textbf{polytopal classification}, the kernel claim when all references are polytopes (Shenfeld and van Handel \cite{ref1}), to a limit therefore requires an estimate. We first treat critical tuples whose block entries are polytopes; rough blocks are replaced at the end of \S\ref{sec:limit}. We transport fine approximations back to a fixed coarse tuple. There finitely many intrinsic normals determine the possible \textbf{traces} of null differences, their restrictions to the support of $S_{B,\Cc^{(i)}}$ for the coarse tuples $\Cc^{(i)}$ introduced below.

Approximate the free entries by increasing sequences of inscribed polytopes with the same affine spans. For these tuples $\Cc^{(i)}$ the maximum Hausdorff error $\delta_i$ tends to zero and $\mu_i=S_{B,\Cc^{(i)}}$ converges weakly to $S_{B,\Cc}$. If no entry is free, apply the polytopal classification directly. Otherwise each $\kappa_I$ has finite support, since the block entries are polytopes. Interpolating on these fixed finite sets gives a finite-dimensional space $\mathcal{R}$ of functions on the sphere, spanned by linear functions (translations) and balanced lifts. Its restriction to $F_{\Cc}$ is injective. Indeed, for an element of $\mathcal{R}$ vanishing on $F_{\Cc}$, test each block with centered bounded-density perturbations of $\kappa_I$. The other balanced terms integrate to zero, forcing the component of the tested block to be linear on $\supp\kappa_I$. Interpolation preserves linear functions and $F_{\Cc}$ spans $\mathbb{R}^n$, so the element is zero. By the polytopal classification and transfer of these traces, each coarse null difference agrees on $\supp\mu_i$ with an element of $\mathcal{R}$.

Fix $\Cc^{(i)}$ and a simple fan refining the normal fans of its entries. Join a finer nested tuple to it by single-vertex deletions, using one simple fan refining the coarse fan and all intermediate entries. A \textbf{fan body} is a full-dimensional polytope whose normal fan is this simple fan. When a free entry $X$ loses a vertex, extend a function given by its values on the rays of the fan: solve the homogeneous mixed-area matrix equation on the rays exposing only that vertex, keeping the values on the other rays. Translating $X$ to contain $0$ in its relative interior makes $h_X$ positive on the deleted rays. For a fan body $R$, the rank bounds give $V(X,X,R,\dots)>0$ in the primitive inequality. On a ray whose row of the restricted matrix is zero, keep the input value. On each other connected component of the restricted matrix, its negative has a positive inverse. The extension fixes linear functions, preserves the mass-weighted test sum and decreases primitive energy by facetwise Alexandrov--Fenchel.

\section{The limit and the replacement of a rough block}\label{sec:limit}

Let $m_{s}(j)$ be the mass at ray $u_j$ after $s$ deletions. Apply the extension of \S\ref{sec:kernel} at each deletion both to the test function and to the constant function $\tau_0=1$, and write $\tau_s$ for the extended constant after $s$ deletions. Dividing by this positive vector $\tau_s$ gives stochastic transitions carrying the weights $\tau_sm_s$ backwards from the coarse end $N$ to the fine end $0$. Since linear functions are fixed, the normalized directions $\frac{u_j}{\tau_{s}(j)}$ form a martingale in this order. Conditional Jensen bounds the mass-weighted squared error of a homogeneous $L_f$-Lipschitz test by $L_f^2\Theta$, where $\Theta=\sum_jm_{0}(j)-\sum_j\frac{m_{N}(j)}{\tau_{N}(j)}$ is the second-moment difference. Returning to unit directions incurs a radial error. Conservation of weighted mass controls both errors by the ordinary mass loss,
\[
\Theta+\sum_jm_{N}(j)\frac{(\tau_{N}(j)-1)^2}{\tau_{N}(j)}=2\sum_j(m_{0}(j)-m_{N}(j)).
\]
Each fine entry lies in its coarse approximation plus $\delta_iB$, so multilinearity and monotonicity bound the mass loss by $O(\delta_i)$ uniformly for $R\subseteq 2B$. Injectivity on $F_{\Cc}$, compactness of the unit sphere of $\mathcal{R}$ and weak convergence give $\int p^2\,\dif\mu_i\geq c\lVert p\rVert_\infty^2$ for some $c>0$ and all large $i$. This absorbs the radial error.

Fix the coarse tuple and fan body. Take refining fan bodies $R_k$ tending to $B$ with $1\leq h_{R_k}\leq 2$, and write $V_k$ for the finer tuple's pairing. For $f$ primitive for $B$, center its fine approximant $g_k$ by subtracting $h_{R_k}\frac{V_{k}(g_k,R_k)}{V_{k}(R_k,R_k)}$. The coefficient tends to zero. Interpolation on coarse spherical arcs and the Picone estimate on their subdivisions give a spectral-gap bound uniform in $k$. The centered tests converge uniformly to $f$ on the sphere. Homogeneity bounds the error at each normalized direction by its length times the uniform error $e_k$. The second moments at both ends of the transport are bounded by the initial mass. The triangle inequality in weighted $L^2$ therefore bounds the transport error of the centered test by $L_f\sqrt{\Theta}+O(e_k)$, so the Lipschitz constant $L_f$ of $f$ may be used in the limiting transport error.

At fixed $i$, the coarse ray masses at refinement $k$ are the atoms of $\frac{S_{R_k,\Cc^{(i)}}}{n}$. These measures converge weakly to $\frac{\mu_i}{n}$ as $R_k$ tends to $B$. By finite dimensionality the lower norm bound on $\mathcal{R}$ persists for large $k$, so the finite estimate bounds the fitted traces in the uniform norm. Pass to a uniformly convergent subsequence. The fine energies converge by mixed-volume continuity, with the same coarse spectral-gap constant throughout the refinement. Weak convergence now gives the limiting squared error, for all large $i$,
\[
\inf_{p\in\mathcal{R}}\int(f-p)^2\,\dif\mu_i\leq A_iq(f)+AL_f^2\delta_i,\quad q(f)=-nV_{\Cc}(f,f).
\]
Here $A$ is uniform in $i$ and $L_f$ is a Lipschitz constant of $f$. For $f=h_K-h_L$ one may take the sum of the radii of origin-centered balls containing $K,L$.

For null $f$ the coarse energy term vanishes at every $i$, however large $A_i$ is. The lower bound on $\int p^2\,\dif\mu_i$ bounds the near minimizers in $\mathcal{R}$. A uniformly convergent subsequence and weak convergence of $\mu_i$ give agreement with $f$ on $F_{\Cc}$. In the formalisation this limit is taken for null $f$, the only case used here: \lean{AFEquality.transport_polytopal_radical} in \lean{AFEquality/TransportLimit.lean} \cite{ref12}.

Now let $I$ be a \textbf{rough} block, one whose entries are not all polytopes. The centered measure $\kappa_I$ spans $E_I$ by criticality. Minkowski existence \cite[\S8.2]{ref11} realizes it as the surface area measure of a body $M$ with interior in $E_I$. Replacing the block by $d-1$ copies of $M$ preserves the maximal blocks and exterior tests by Esterov and Khovanskii's composite-body formula \cite[Definition 5 and Theorem 3]{ref4} and Esterov's mixed-fiber-body construction \cite{ref5}. The supporting halfspaces with normals in $\supp\kappa_I$ cut out $M$. Otherwise the convex hull of $M$ and a point outside $M$ satisfying them would have the same support function there. Minkowski's first inequality would bound the hull's volume by that of $M$, contradicting strict inclusion. Finite subcovers at distance $\varepsilon$ from $M$ give circumscribed polytopes $Q$ tending to $M$ with facet normals in $\supp\kappa_I$.

Let $E=E_I$ and let $D$ consist of $B$ and the references outside $I$. Define the projection $\Pi_If$ modulo linear functions by requiring, for every intrinsic $(d-1)$-tuple $A$,
\[
n!V_{n}(f,A,D)=d!(n-d)!V_{E^\perp}(P_{E^\perp}D)V_{E}(\Pi_If,A).
\]
The mixed volume $V_{E^\perp}(P_{E^\perp}D)$ is positive by the rank bounds. The product formula gives $\Pi_IJ_Ip=p$ modulo linear functions and sends balanced lifts from other blocks to zero under $\Pi_I$. For null $f$, testing the block gives $\int\Pi_If\,\dif\kappa_I=0$. Subtract the balanced lifts $J_I\Pi_If$ of all blocks, leaving a null residual with zero projections.

A zero block projection keeps the residual primitive under replacement by $d-1$ copies of any full-dimensional intrinsic body. By the composite-body formula its signed square is proportional, with fixed positive factor, to the integral of one intrinsic support difference $p$ against the replacement area measure. This integral is nonpositive, with equality at $\kappa_I$. For bounded $t$ with $\int ut(u)\,\dif\kappa_{I}(u)=0$, Minkowski existence realizes $(1\pm\varepsilon t)\kappa_I$ for small $\varepsilon$. Since the signed square attains its maximum $0$ at $\kappa_I$, its first variation vanishes there, which gives $\int pt\,\dif\kappa_I=0$. Taking $t$ to be the residual of $p$ from linear functions in $L^2(\kappa_I)$ makes $p$ linear on $\supp\kappa_I$. Each approximating area measure integrates that linear function to zero. The primitive-space test gives exact nullity.

Replace blocks successively, subtracting each current projected lift just before replacement. At the resulting polytopal blocks, let $e$ be the error of the residual's decomposition, so $e$ vanishes on the approximating support. Write $\nu_I$ for the current polytope's intrinsic area measure and $t$ for the residual of $\Pi_Ie$ from linear functions in $L^2(\nu_I)$. For small $\varepsilon$, the composite-body formula gives ambient support domination for $(1+\varepsilon t)\nu_I$. Both tests annihilate $e$, so $\int(\Pi_Ie)t\,\dif\nu_I=0$. Thus each block component agrees with the corresponding projection modulo linear functions on $\supp\nu_I$. Subtract the linear discrepancy and take the common convex hull of the two representing bodies. The resulting nonnegative differences have zero intrinsic integral, hence their lifts have zero ambient integral by the product formula. Absorb the linear terms into the translation.

Choose projection representatives orthogonal to linear functions in spherical $L^2$. Mixed volumes against intrinsic balls bound the composite bodies' diameters, so translation to contain the origin gives bounded representatives at each replacement. Blaschke selection and uniqueness modulo translation give continuity of the centered projections. All projections of the initial residual vanish, so the successive corrections and final projections tend uniformly to zero. The translations stay bounded since $F_{\Cc}$ spans. Take a subsequential limit and restore the initial balanced lifts.

\section{A local test for positive mass}\label{sec:local}

In the chart $y\mapsto(y,-1)$ the three support functions become convex functions $f_1,f_2,f_3$ on $\mathbb{R}^3$. Let the \textbf{flat} $V_{i}(x)$ be the space of directions of two-sided segments through $x$ on which $f_i$ is affine. This space is parallel to the minimal face containing $x$ of a \textbf{contact set}, the set where $f_i$ agrees with a supporting affine function. The flat of a sum $\sum_{i\in I}f_i$ is the intersection $\bigcap_{i\in I}V_i(x)$. Thus the chart form of $\Ext$ is the set $E$ where $\dim\bigl(\bigcap_{i\in I}V_{i}(x)\bigr)\leq 3-|I|$ for every nonempty $I\subseteq\{1,2,3\}$. Radial projection identifies mixed Monge--Amp\`ere mass with mixed area weighted by the absolute vertical component of the unit normal [\citen{ref10}, \S4.2; \citen{ref2}, Lemmas 5.2--5.4]. This weight is positive. We show for any three finite convex functions on $\mathbb{R}^3$ that each ball meeting $E$ has positive mixed mass.

Suppose an open ball $D$ of zero mass contains $x\in E$. Comparison with the convex boundary envelope, the largest convex function on a closed ball that is at most the given entry on the boundary sphere, makes each flat at $x$ a line, the \textbf{ruling} of that entry. Fix one entry, the \textbf{base} entry; the other two are its \textbf{partners}. The base ruling persists on its \textbf{chord}, the part of the ruling line through $x$ in the largest open ball centered at $x$ inside $D$. Replacing either partner by the ball gives a \textbf{comparison measure}, the mixed measure of the base entry, the ball and the other partner, whose support contains every interior chord point $z$. Envelope contact puts $z$ in the convex hull of the partner's contact points on each sphere about $z$ in the closed centered ball; we call this the \textbf{boundary-hull property}. Among at most four barycentric weights one is at least $\frac{1}{4}$. If its vertex has displacement $w$, both $z\pm\frac{w}{4}$ are contacts. For the minus sign, multiply the weights by $\frac{5}{4}$ and subtract $\frac{1}{4}$ from the selected weight.

A partner flat at a chord point that is a plane contains the base direction. Shrink to a ball whose intersection with the plane lies in the contact patch. Subtract the supporting affine function. The difference vanishes on the entire planar section, so its restriction to either half-ball extends by zero to a convex function on the ball. These two nonnegative convex functions, the \textbf{split functions}, sum to the difference. A base chord transverse to the plane would carry comparison support from the positive side of a split function to its zero side by the boundary-hull property. The dimension test now forces all three entries to be affine in the base direction at each nonextreme point on the chord. The \textbf{extreme trace}, the set of chord points in $E$, is closed on compact interior subchords. Call each open component of its complement in the chord a \textbf{gap}.

Suppose a partner has a ruling distinct from the base ruling and its flats along the chord lie in one plane containing the chord. Then the two-sided segments $[z-\frac{w}{4},z+\frac{w}{4}]$ found above fill a relative disk in that plane. At fixed transverse height their offsets have compact graph and interval fibers over the base parameters, so their union is connected and reaches both sides of the center. Zero normal flux across this disk forces the planar mixed measure of the other two entries to vanish there. Distinct rulings at the center would give positive planar mass in every neighborhood \cite[Corollary 1.16]{ref2}. Thus the remaining ruling coincides with the base ruling.

\textbf{The extreme set has empty interior.} Suppose a ball in $D$ lies in $E$. The three-index test excludes three coincident rulings. On a smaller ball choose labels so the $f_1$-ruling differs from both others. Write its chords as $X(y,s)=(y+sw(y),s)$ with planar label $y$ and height $s$. Projection along a chord sends $(v,t)$ to $v-tw(y)$. The transverse mixed Hessian tensor of $f_1,f_2$ has two expressions.

First, integration by parts localized to subgradients of $f_3$ gives a rank-one density in the projected $f_3$-direction. Second, in the horizontal conjugate chart of $f_1$, the tensor has matrix weight $A_y+sB_y$ against the bending measure of $f_2(X(y,s))$ and a nonzero label measure. Bending is the second derivative in $s$ as a measure. The conjugate is affine in height on common slopes, and the cofactor is linear in two dimensions. Take as label measure the sum of the two endpoint half-traces of the cofactor measures. The endpoint density matrices are positive semidefinite with traces summing to two almost everywhere. Their interpolation has positive trace at every interior height on the same conull label set.

Fix a label where the two expressions agree almost everywhere for the bending measure. This measure charges every open interval since the $f_1$- and $f_2$-rulings differ. A kernel vector at one interior height gives a nonnegative affine quadratic form with an interior zero, so it belongs to the kernel at every height. The matrix thus has constant rank-one range. By continuity all projected $f_3$-directions along the chord lie in that line. Its inverse image is a plane containing the chord and all these rulings. The planar argument forces the $f_2$- and $f_1$-rulings to coincide, a contradiction.

\section{The ruled surface and the support identities}\label{sec:ruled}

\textbf{Why two rulings must coincide.} Suppose the three rulings are distinct at an extreme point. We first show that each oriented half-ruling there returns to $E$ arbitrarily near the point. Otherwise it has a \textbf{one-sided gap}, an open initial segment disjoint from $E$. If the three rulings are coplanar, a one-sided gap gives triangles on which both partners are affine. Decomposing the gap direction along the two partner lines propagates gaps on those rays. Their triangles then cover a disk of tangential flats, contradicting planar flux.

If the three rulings are linearly independent, take the ruling of a second entry as base ruling. A transverse ruling would pierce a partner's planar flat if the gap failed to propagate to nearby extremes. Call the points $b\in E$ on the base ruling near the extreme point, where the base ruling returns to $E$, \textbf{returning base points}. Along a partner trace through each returning base point $b$, the contact-plane slope varies and agrees at gap endpoints. Extending it constantly across gaps shows that the trace attains an interval of slopes. The triangles fill an open wedge whose contact planes contain $b$ and exclude the base direction. Wedges for different $b$ are disjoint, so separability allows only countably many returning base points. Yet the same interval argument on the base trace gives uncountably many slope values. This argument is formalised as \lean{AFEquality.Parabolic.GapNullBall.independent_frame_returns} in \lean{AFEquality/IndependentGapPages.lean} \cite{ref12}.

Call a chord point outside $E$ a \textbf{missing point}. A missing point on an interior subchord starting at an extreme point would have a last point of $E$ before it, by closedness of the extreme trace. The half-ruling at that last point toward the missing point returns to $E$ arbitrarily near it, a contradiction. Thus while the lines remain distinct, extremes fill their local rulings. Sweeping one along another gives a rectangle in $E$. Each subrectangle contains a transverse segment, since otherwise the transverse sweep gives $E$ interior. Variation of tangent planes supplies three pairwise skew ruling lines. They determine a split, that is doubly ruled, quadric with their common transversals in its other ruling family. On an open strip the third direction would give a third line through a regular point, impossible because the quadratic part on the tangent plane is a nonzero binary quadratic form. The three-index test excludes three equal rulings. Hence exactly two coincide, and continuity fixes the pair on nearby extremes.

Label the coincident pair $f_2,f_3$, so $f_1$ has the other ruling. Crossings of the planar contact strips over gaps constrain their slopes. An initial gap forces one side of its partner ruling to miss $E$ along a fixed length. Exchanging the two ruling families, this gap on the partner ruling forces one side of the original ruling to miss $E$ along the same length. That side is not the one opposite the initial gap, because points of $E$ accumulate at the point along the original ruling and, by the initial gap, only from the opposite side. Hence the original ruling has no return to $E$ within that length (\lean{AFEquality.Parabolic.oriented_gap_length_of_partner_pages} in \lean{AFEquality/GapLengthOrder.lean} \cite{ref12}). This bounds gaps below near a point with short returns on all four half-rulings. Closed traces and plane variation supply such a point in every neighborhood. Shrinking gives a gap-free rectangle and an open quadric patch. A projective chart $\frac{\alpha}{\beta}$ puts the patch on $Q=\{z=xy\}$, replacing each $f_i$ by its perspective $\beta\bigl(f_i\circ\bigl(\frac{\alpha}{\beta}\bigr)\bigr)$ for $\beta>0$. Taking convex boundary envelopes preserves zero mass and the patch rulings.

A surface of extremes can have empty interior. Fix an interior point $x_0$ of the patch, and call the points of $E$ not on $Q$ \textbf{off-quadric extremes}. Two consequences of the same envelope geometry exclude this surface.

\textbf{\boldmath Off-quadric extremes cannot accumulate at $x_0$.} Otherwise the gap bound gives ruled squares of uniform width through approaching extremes. Strips on split quadrics to one side of $Q$ give \textbf{sheets}, graphs of continuous functions over a fixed horizontal window on which the height $z-xy$ above $Q$ has constant sign. The maximum and minimum absolute heights of these sheets are comparable on the window. Rescale by each sheet's height, subtract a supporting plane from $f_2$, and normalize its transverse second difference to one. Convex compactness preserves this second difference in the limit, while $f_1$ tends to a convex function of one horizontal coordinate. Contact intervals confine the mixed Hessian to regions of zero outward flux, giving zero mixed bending on a planar slice at small positive height in the limit. But the limit of $f_1$ bends on every interior interval there, and that of $f_2$ has positive transverse second difference. The planar product formula gives positive mixed bending, a contradiction.

\textbf{\boldmath Every small box about $x_0$ contains an off-quadric extreme.} Take boxes of horizontal width $2r$ and vertical thickness of order $r^2$. For small $r$, each entry has disjoint subgradient images on a suitable pair of opposite faces. For each entry choose a \textbf{separator}, a Lipschitz function of the slope taking the value $0$ on one of these images and $1$ on the other. The separators for $f_2,f_3$ admit a single choice such that on each common ruling at least one is constant on its subgradient fiber. This choice is proved only in the Lean formalisation \cite{ref12}: \lean{AFEquality.Parabolic.exists_ruled_separator_pair} in \lean{AFEquality/RuledSeparatorChoice.lean}.

Fix target values $c_i\in(0,1)$. In cube coordinates let $A_i^-$ and $A_i^+$ be the projections to the box of the parts of the $i$th subgradient graph with separator value at most and at least $c_i$, respectively. Both sets are compact and together cover the box. The difference of their distance functions has opposite weak signs on the designated faces. Poincar\'e--Miranda gives a common zero of the three differences. At this point both distances in each pair vanish. Connectedness of each subgradient fiber and continuity of its separator give the target value $c_i$. The details of this step are given only in the Lean formalisation \cite{ref12}: \lean{AFEquality.Separator.level_nonempty} in \lean{AFEquality/SeparatorValues.lean}. The set of points attaining the triple is compact. Any extreme point of its convex hull still attains the triple. A common affine segment through that point would preserve the attaining subgradients, contradicting extremality in the hull.

To bound the targets attained on $Q$, label the common rulings by $t$, writing their points as $(s,t,st)$ on a fixed window $-W\leq s\leq W$, $W>0$. For either partner, affinity along the ruling makes each subgradient $p$ at an interior point support that entry at both endpoints. Its evaluations on $(0,1,-W)$ and $(0,1,W)$ are ordered across labels by convexity along the endpoint lines. Its evaluation on $(1,0,t)$ is the slope along the ruling. This slope is Lipschitz in $t$ by the endpoint difference formula on the compact window, so adding a fixed linear function of $t$ makes it nondecreasing. The three directions are independent. Inverting their evaluations recovers $p$ as a locally Lipschitz function of $t$ and the three coordinates, including the linear correction.

Collect these coordinates for both entries, together with $t$. The vectors are ordered coordinatewise across labels. Each coordinate has positive width at only countably many labels, since its width intervals have disjoint interiors. At each exceptional label the singleton separator image makes the paired values planar null. The remaining vectors form a chain parametrized by their coordinate sum with Lipschitz inverse, since each coordinate increment is bounded by the sum increment. Recovering the paired separator values is locally Lipschitz, so this part of the image also has planar measure zero. Allowing every value of the $f_1$-separator still gives a null set of triples. The details of this paragraph and the preceding one are given only in the Lean formalisation \cite{ref12}: \lean{AFEquality.Parabolic.null_ruled_slope_pairs} in \lean{AFEquality/RuledSlopeValues.lean} and \lean{AFEquality.Parabolic.RuledSeparatorPair.null_quadric_values} in \lean{AFEquality/RuledPieceNull.lean}.

Discard also the values of the countably many open-cell slopes in each coordinate and the null set from singleton subgradients on shared planar flats, given by Lipschitz parametrization. At a remaining triple the selected point lies off $Q$. It is either extreme or on a common planar flat of two entries kinked across its plane.

To exclude the planar flat, intersect the two contact sets for the midpoint slopes of the kinks. For a pair involving $f_1$, crossings with the rulings confine the intersection inside the envelope ball. For $f_2,f_3$, the edge identities keep the clipped intersection away from the sphere and convexity identifies it with the full intersection. On this compactly contained intersection the two midpoint-slope divergence identities, one per kink, make the third entry affine. The selected point lies in its relative interior, giving the forbidden common segment. Shrinking boxes therefore produce off-quadric extremes accumulating at $x_0$, contrary to the first conclusion.

This contradiction proves the local positive-mass assertion. Rotating the charts and applying the upper inclusion \cite{ref2} proves Theorem~\ref{thm:support} in dimension four.

\end{document}